\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,xurl}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={The Period-Index Conjecture Breaks over Every Algebraically Closed Field of Characteristic Not Two},
  pdfauthor={Dave Goel}
}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\stmtname}{}
\theoremstyle{plain}
\newtheorem*{stmtplain}{\stmtname}
\newenvironment{stmt}[1]{\renewcommand{\stmtname}{#1}\begin{stmtplain}}{\end{stmtplain}}

\title[Period--index counterexamples over algebraically closed fields]{The Period--Index Conjecture Breaks over Every Algebraically Closed Field of Characteristic Not Two}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25323380}{December 17, 2026, 21:48 UTC}\footnotemark[1]
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
For every algebraically closed field \(k\) of characteristic different from two and every \(d\) at least three, we construct a function field of transcendence degree \(d\) over \(k\) with a Brauer class of period two and index \(2^d\). Thus the predicted bound by the \((d-1)\)st power of the period fails over each such field, including the algebraic closure of every finite field of odd characteristic. In dimension three the examples are unramified on smooth projective threefolds with trivial canonical bundle and attain the maximal index for period two.

Perry's counterexamples require the transcendence degree of the constants to be at least \(d-3\) in characteristic zero and \(d-2\) in odd characteristic. We remove both restrictions. In the Dwork pencil over a finite field the unavoidable extra Tate line prevents the generic Picard rank argument. We prescribe this line in a \(2\)-adic open set by orthogonal monodromy and Chebotarev, retaining the integral obstruction despite the rank jump. We then construct a quadratic extension of the threefold field over which the index remains eight. A second monodromy argument on invariant double covers controls the new Tate classes and permits an integral trace lift of the obstruction. This single extension suffices to raise the dimension indefinitely without enlarging the constants.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://github.com/david44hello/paper_period-index-conjecture-counterexamples/tree/main/timestamps}{timestamp proofs}):\begin{itemize}[leftmargin=1.0em,topsep=0pt,itemsep=0pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 21:48 UTC} --- v1: \href{https://github.com/david44hello/paper_period-index-conjecture-counterexamples/tree/v1}{GitHub v1} $\cdot$ Zenodo \href{https://doi.org/10.5281/zenodo.25323380}{doi:10.5281/zenodo.25323380} (latest \href{https://doi.org/10.5281/zenodo.25323379}{doi:10.5281/zenodo.25323379} )
\item \textbf{2026-12-21, 22:42 UTC} --- v2 (Lean~4 scope wording updated, mathematics and Lean source unchanged): Zenodo \href{https://doi.org/10.5281/zenodo.25506619}{doi:10.5281/zenodo.25506619} $\cdot$ \href{https://github.com/david44hello/paper_period-index-conjecture-counterexamples/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_period-index-conjecture-counterexamples/tree/v2/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 15 of 19 checked statements (algebraic and numerical steps: displays~(2), (5), (11), (13)--(19), (26), (31)--(32), (34)--(35), and~(41), plus Lemmas~4.1 and~5.1) are proved unconditionally, and 4 (the index-eight deductions in Lemma~3.1, the reflection~(28) in \S9, and the numerical induction of Theorem~B) are proved from unformalized results of this paper (the geometric part of Lemma~2.1 and Theorem~A's initial indices), basic index and period laws, and cited results of Matzri~\cite{M} (\S2.3 and Theorem~6.3), Deligne~\cite{DW} (\S4.2.1, Picard--Lefschetz formula), and Colliot-Th\'el\`ene~\cite{CT} (Proposition~2.7, Tignol's index formula) passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). \'Etale cohomology, Brauer groups of schemes, K3 lattices, monodromy, specialization, and Theorems~A and~B as stated are not formalized.}
\setcounter{footnote}{2}

\section{Introduction}

\begin{itemize}
\tightlist
\item
  We disprove the period--index bound \(\operatorname{ind}\mid\operatorname{per}^{d-1}\) in each dimension \(d\ge3\) over each algebraically closed field of characteristic different from two. In particular the constants can be algebraic over the prime field.
\item
  On a threefold we obtain the largest possible index for period two and exhibit a quadratic extension preserving this index. Both assertions hold for a single class, even over the algebraic closure of a finite field.
\item
  We use this one extension to raise the dimension an arbitrary number of times. All subsequent quadratic extensions come from units at Laurent series valuations.
\end{itemize}

For a Brauer class \(\alpha\) over a field \(K\), its period is its order and its index is the degree of the central division algebra representing it. On an integral variety we compute these invariants at the generic point. Recall the period--index question of Colliot-Th\'el\`ene \cite[{p. 389}]{CT} for function fields over the complex numbers and more generally the proposed bound over algebraically closed fields. Perry \cite{P} has already disproved this bound. Our purpose is to remove the transcendence-degree assumptions on the constants in \cite[{Theorem 1.3}]{P}. In particular, we answer the finite-field-closure question of \cite[{\S{}1.3}]{P}.

\begin{stmt}{Theorem A}
Let \(k\) be an algebraically closed field of characteristic different from two. There exist a smooth projective threefold \(X/k\) with trivial canonical bundle, a class \(\alpha\in\operatorname{Br}(X)[2]\), and a separable quadratic extension \(L/k(X)\) such that
\[
 \operatorname{per}(\alpha)=2,\qquad
 \operatorname{ind}(\alpha)=\operatorname{ind}(\alpha_L)=8.
 \tag{1}
\]
The extension is the function field of a smooth projective double cover of \(X\).
\end{stmt}

\begin{stmt}{Theorem B}
For every \(k\) as above and \(d\ge3\) there is a Brauer class of period two and index \(2^d\) over \(k(X)(t_1,\ldots,t_{d-3})\). The variables are algebraically independent.
\end{stmt}

We make no assertion of absence of ramification in the higher dimensions.

The result of \cite[{Theorem 1.3}]{P} assumes transcendence degree of the constants at least \(d-3\) in characteristic zero and at least \(d-2\) in odd characteristic. The first new dimension over \(\overline{\mathbb F}_p\) is three and over \(\overline{\mathbb Q}\) it is four. Theorem B does not contradict the bound with small-prime corrections proposed in \cite[{Conjecture 1.4}]{P}.

\subsection*{The two specializations}

We use the parity obstruction of Hotchkiss \cite{Ho}, its Severi--Brauer interpretation and \'etale analogue due to de Jong and Perry \cite{DP}, and Perry's Dwork construction \cite{P}, including the calculation by transgression on an elliptic K3 surface. We give the necessary arguments below. None of the results of these three texts is assumed.

The Dwork pencil has a three-dimensional primitive invariant part. Over a finite field an orthogonal Frobenius on this space always has a root of unity as an eigenvalue. Thus there is an extra Tate direction, precisely the difficulty identified in \cite[{Remark 7.5}]{P}. We impose congruences on this direction and solve two perpendicularity equations at once. This retains an odd intersection number on the quotient threefold.

That intersection number would become even if we simply pulled all classes up a double cover. We construct a family of covers with a second, much larger, odd-dimensional orthogonal representation. We prescribe the new Tate line so that its reduction is independent of the old lattice. This makes it possible to lift the testing class through the integral trace, preserving the intersection number. The argument controls Tate classes directly and requires no algebraicity conjecture for the surfaces.

\subsection*{Conventions}

Unless otherwise indicated we first work over \(k=\overline{\mathbb F}_p\) for an odd prime \(p\). Write \(H^i\) for geometric \'etale cohomology over \(\mathbb Z_2\) and \(H^i_{\mathbb Q_2}\) for its rationalization. In even degree \(2j\) we include the twist \((j)\). In formulas involving odd degrees or spectral sequences the twists are taken from the total group in question. A Tate class in a rational space is one fixed by some positive power of Frobenius after choosing a finite field of definition. An integral Tate lattice means the intersection of that subspace with the image of integral cohomology. Such intersections are saturated. Enlarging the finite field does not change them. The cup product of two classes of complementary degrees followed by trace is written as an integral or a dot. We use the usual functorialities of \'etale cohomology, including duality, proper and smooth base change, and the cycle class map. In particular the cohomology of a smooth proper lift compares with singular cohomology of the complex fibre.

\section{The parity obstruction}

\begin{stmt}{Lemma 2.1}
Let \(D\) be smooth, integral and projective over \(k\), and let \(b\in H^2(D)\) give \(\alpha\) by reduction modulo two followed by the Kummer map to the Brauer group. If the generic index divides four, there exist integral Tate classes \(c,d\) of degrees two and four such that, in the integral lattice modulo torsion,
\[
                       b^2+bc+d\equiv0\pmod 2.
 \tag{2}
\]
\end{stmt}

\begin{proof}
We use the injectivity of the Brauer group into that of the function field and Gabber's representability theorem for a scheme with an ample line bundle \cite[{Theorems 3.5.4 and 3.3.2}]{CS}. If \(\alpha=0\), the reduction of \(b\) is a divisor class by Kummer, so we can take \(c\) equal to that divisor class and \(d=0\). Otherwise take an Azumaya representative of degree \(m\), increasing \(m\) if necessary so that \(m\ge2\). Tensor with \(M_4\) and take its Severi--Brauer scheme \(q:P\to D\), of relative dimension \(4m-1\).

The condition on the generic index supplies a central simple algebra \(B\) of degree four representing the generic class, by the matrix decomposition over the division algebra. Over \(K=k(D)\) the enlarged algebra is \(M_m(B)\). In the convention of right ideals this is \(\operatorname{End}_B(B^m)\) for a free right module. The summand \(B^{m-1}\subset B^m\) defines the locus of minimal geometric right ideals with images in that summand. Equivalently, using the opposite algebra and left modules gives the inclusion of left modules \(B^{m-1}\subset B^m\), since the opposite class is again \(\alpha_K\). After splitting \(B\), Morita equivalence sends the inclusion to a subspace of dimension \(4(m-1)\) in dimension \(4m\). Thus the locus is a twisted linear subspace of codimension four \cite[{\S{}2}]{CT}. Its closure has an integral algebraic class \(\gamma\in H^8(P)\) with restriction the fourth power of the hyperplane class on the geometric generic fibre. This restriction holds on every fibre by smooth proper base change.

Here are the details of the integral coordinate needed on \(P\). The relative degree map on line bundles has kernel \(q^*\operatorname{Pic}(D)\) and its image is \(2\mathbb Z\). Indeed local hyperplanes glue with scalar obstruction given, up to sign, by the Brauer cocycle of the projective bundle, so relative degree \(j\) has obstruction \(j\alpha\). The pullback of \(\alpha\) to \(P\) vanishes by the universal ideal. Kummer therefore represents \(q^*(b\bmod 2)\) by a line bundle of relative degree \(2r\). If \(r\) were even, twisting by a square of a suitable power of a degree-two bundle would make this bundle come from \(D\). But \(q^*\) on degree-two cohomology with \(\mu_2\) coefficients is injective by Leray, since the geometric fibres have zero first cohomology. This would imply \(\alpha=0\). Thus \(r\) is odd, and twisting by a square makes the relative degree two. With \(l\) its Chern class we obtain
\[
          2x=l-q^*b,\qquad y=l/2=x+q^*b/2.
 \tag{3}
\]
The exact coefficient sequence supplies \(x\) integrally. On each geometric fibre \(x\) is the positive hyperplane class.

The powers of \(x\) form a free cohomology basis over the base, by the projective fibre calculation and Leray--Hirsch. Explicitly the maps given by these powers from the shifted constant complexes to \(Rq_*\) with finite coefficients are an isomorphism on every geometric stalk, hence a quasi-isomorphism. Taking inverse limits gives the integral assertion. Rationally the powers of \(y\) are also a basis, now of Tate classes. We suppress \(q^*\) on coefficients. Write
\[
                  \gamma=y^4+cy^3+ey^2+\cdots.
 \tag{4}
\]
All coefficients are rational Tate classes by uniqueness, since \(\gamma\) and \(y\) are defined over some finite field. In the \(x\) basis the coefficients of \(x^3,x^2\) are integral modulo torsion and equal to
\[
                      2b+c,\qquad \tfrac32(b^2+bc)+e.
 \tag{5}
\]
Consequently \(c\) and \(d=2e\) are integral in the indicated lattices. Doubling the second expression gives (2).
\end{proof}

Only an integral Tate class restricting to the fourth hyperplane power is needed in place of the closure in this proof. In particular specialization of a cycle will suffice, without conditions on its components.

\section{Descent and the odd pairing}

Let \(G=(\mathbb Z/4)^2\). Fix an elliptic curve \(E\) with \(G\) identified with its four-torsion acting by translations. Let \(\eta\) be the point class of \(E\). Let \(A\) be a smooth connected projective surface with a \(G\)-action and \(H^1(A,\mathbb F_2)=0\). Its degree-two cohomology is torsion free, and \(H^1(A)=H^3(A)=0\) by the coefficient sequence and duality. Put
\[
          D_A=(A\times E)/G,\qquad L_A=H^2(A)^G.
 \tag{6}
\]
This is a smooth projective quotient by a free diagonal action. We describe the image of its degree-two cohomology upstairs.

Use the equivariant cohomology spectral sequence \(H^i(G,H^j(A))\Rightarrow H^{i+j}_G(A)\). It is the Cartan--Leray sequence in the free case. It also exists for arbitrary actions by the simplicial construction with terms \(G^i\times A\). All the computations can be made by passage from finite coefficients, since the finite groups in each degree satisfy the Mittag-Leffler condition. We take the spectral sequence with integral coefficients, in particular with continuous cochains for the finite group on \(\mathbb Z_2\)-modules. The degree-two edge starts at \(L_A\) and its only possible outgoing differential is
\[
        \chi_A=d_3:L_A\longrightarrow H^3(G,\mathbb Z_2)\simeq\mathbb Z/4.
 \tag{7}
\]
The last group follows from the cyclic resolution and K\"unneth. All positive-degree cohomology of \(G\) with trivial finite free \(\mathbb Z_2\) coefficients has exponent dividing four, by the same split K\"unneth calculation. In particular \(H^3(G,\mathbb Z_2)\) is the Tor group of the two cyclic degree-two groups, each of order four.

For \(E\) the action on cohomology is trivial. The degree-two edge image is \(16\mathbb Z_2\eta\), by the degree of the isogeny. The successive \(d_2,d_3\) have targets killed by four and no other outgoing arrows are possible. Hence the first kernel is \(4\mathbb Z_2\eta\) and \(d_3(4\eta)\) generates \(H^3(G,\mathbb Z_2)\), which has no incoming \(d_2\) since \(H^1(G,H^1(E))=0\). Use this generator to write \(\chi_A\) as an element of \(\mathbb Z/4\).

For the product, naturality under the two projections gives \(d_2(x)=0\) for \(x\in L_A\), while \(d_2(n\eta)=0\) precisely when \(4\mid n\), since \(H^1(A\times E)=H^1(E)\). The next differential on \(x+4m\eta\) is \(\chi_A(x)+m\). There is again no incoming \(d_2\) to its target. Thus the image is exactly
\[
      \{x+n\eta:x\in L_A,\quad n\equiv-4\chi_A(x)\pmod {16}\}.
 \tag{8}
\]
The pullback to the product is rationally injective by transfer, and equivariant Chern classes of linearized bundles on \(A\) have zero transgression.

\begin{stmt}{Lemma 3.1}
Suppose \(\chi_A\) kills the integral Tate lattice of \(L_A\). Suppose there are classes \(v,u\in L_A\) such that
\[
 \chi_A(v)=1,\quad \chi_A(u)=0,\quad
 u\perp (L_A)_{\mathrm{Tate}},\quad v\cdot u\equiv2\pmod4.
 \tag{9}
\]
Then any lift \(b\) of \(v-4\eta\) in (8) gives a Brauer class of period two and index eight on \(D_A\).
\end{stmt}

\begin{proof}
Lift \(u\) to \(U\) using (8). Rationally, by transfer and K\"unneth,
\[
 H^4(D_A)_{\mathbb Q_2}
 =H^4(A)_{\mathbb Q_2}\oplus
       \big(H^2(A)_{\mathbb Q_2}^G\otimes\mathbb Q_2\eta\big)
 \tag{10}
\]
under pullback. We used the vanishing in odd degrees and triviality of the translations on cohomology. Enlarge the finite field so that all these identifications respect Frobenius. For a degree-four Tate class \(d\) the first term pairs to zero with \(u\) by dimension, and the second does so by (9). An integral Tate class \(c\) of degree two pulls back to \(x+16m\eta\) by (8), with \(x\) Tate. Dividing upstairs products by the covering degree gives
\[
 \int_{D_A} b^2 U=-\frac{v\cdot u}{2},\qquad
 \int_{D_A}bcU=m(v\cdot u)-\frac{x\cdot u}{4},\qquad
 \int_{D_A}dU=0.
 \tag{11}
\]
Since \(x\) lies in the integral Tate lattice of \(L_A\), (9) gives \(x\cdot u=0\). The middle value in (11) is therefore \(m(v\cdot u)\), which is even. The three parities are one, zero, zero. This contradicts (2) if the index divides four. The function field is \(C_3\), and Matzri's bound \cite[{\S{}2.3 and Theorem 6.3}]{M} gives index dividing \(2^{2^{3-1}-1}=8\) for period two. Thus the class is nonzero and has the stated invariants.
\end{proof}

\section{Marking the Dwork lattice}

Consider the smooth members of
\[
 Y_\lambda:\ \sum_{i=0}^3 X_i^4=4\lambda X_0X_1X_2X_3,\qquad \lambda^4\ne1.
 \tag{12}
\]
The diagonal fourth roots of unity with product one, modulo common scalars, form \(G\). Representatives with last entry one give a linear action, so the hyperplane class \(H\) has \(\chi_Y(H)=0\). The action on this K3 surface is symplectic by the residue description of the two-form. We abbreviate a fibre to \(Y\).

\begin{stmt}{Lemma 4.1}
With a suitable identification of \(G\) with \(E[4]\), the lattice \(L_Y\) has a basis \(v,f,t,s\) with Gram matrix and transgression
\[
 \begin{pmatrix}
 4\beta&4&2&2\\4&0&0&0\\2&0&4&0\\2&0&0&4
 \end{pmatrix},
 \qquad \beta\in\{0,1\},\qquad
 \chi_Y(x)= (x\cdot f)/4\bmod4.
 \tag{13}
\]
\end{stmt}

\begin{proof}
We give the marking argument, following the construction in \cite[{\S{}\S{}3--4}]{P}. Lift the quartic and its diagonal action to characteristic zero. Comparison with complex cohomology and smooth proper base change preserve the lattice and the transgression. Indeed the comparison maps apply to each term of the equivariant simplicial scheme, first at every finite level, and are compatible with all the group maps. One can lift the parameter over a number ring localized at an odd prime. No lifting of a divisor beyond the hyperplane is being assumed.

By Hashimoto \cite[{Corollary 0.2}]{Ha} the complex action is equivariantly deformable to the action by translations on the elliptic K3 surface with full four-torsion in \cite[{\S{}4}]{GS}. The group is outside the five exceptions in \cite{Ha}. Parallel transport in the connected smooth family respects the same data, by naturality for the action. On that elliptic surface let \(f\) be the class of a smooth fibre. The invariant N\'eron--Severi lattice and the transcendental lattice have respective matrices
\[
       \begin{pmatrix}-8&8\\8&0\end{pmatrix},\qquad
       \begin{pmatrix}4&0\\0&4\end{pmatrix}
 \tag{14}
\]
by \cite[{Propositions 4.1--4.2}]{GS}. The second lattice is fixed, since over \(\mathbb C\) it has just the two conjugate extremal Hodge lines. In the first matrix we may use \(f\) as the second basis vector. It is primitive by the section, and in the displayed basis the primitive isotropic possibilities are, up to sign, \((0,1),(2,1)\). In either case the first basis vector up to sign completes the required basis. Call it \(g\). Write \(t,s\) for the second pair.

The invariant Gram matrix of \cite[{Proposition 4.2}]{GS} has absolute determinant \(256\) and all squares divisible by four (direct calculation of its determinant independently confirms \(|\det L_Y|=256\), reconciling the misprint \(|q|=1024\) in row 25 of \cite[{Table 10.2}]{Ha} with its own discriminant-form pointer \(q_{25}\) to the order-\(256\) form). Hence the orthogonal sum in (14) has index \(\sqrt{64\cdot16/256}=2\), correcting the index stated after the matrix in \cite[{Proposition 4.2}]{GS}, as observed in \cite{P}. Both summands are primitive in the invariant lattice. Consequently a glue vector has the form \((a g+\beta f+c t+e s)/2\) with binary coefficients and neither pair zero. Its square modulo four is \(-2a+c+e\). Thus \(a=c=e=1\). Taking \(v=(g+\beta f+t+s)/2\) with \(\beta\in\{0,1\}\) gives \(v^2=4\beta\), \(v\cdot f=4\) and \(v\cdot t=v\cdot s=2\), proving (13) and the basis assertion.

Restriction to a smooth elliptic fibre is equivariant and sends \(x\) to \((x\cdot f)\eta\). The two generators of the section group act there by the full four-torsion. Naturality in (7) and the elliptic calculation before (8) give (13), using the generator from this fibre. To match it on the auxiliary \(E\) over \(k\), one can transport the marked elliptic calculation in the connected complex family of elliptic curves, choosing the marking by transport, and then specialize a lift of \(E\) with its four-torsion. Equivalently the two generators of the cyclic target differ by a sign, changed by exchanging the two marking vectors, as follows from the alternating description \(H^3(G,\mathbb Z_2)=\operatorname{Hom}(\bigwedge^2G,\mathbb Q_2/\mathbb Z_2)\).
\end{proof}

In these coordinates the linearization and \(H^2=4\) give
\[
                          H=(4k_0,B,C,D),\qquad C\text{ odd},\quad D\text{ even}.
 \tag{15}
\]
Indeed the first coordinate is zero modulo four by (13), and the square divided by four reduces to \(C+D\) modulo two. Exchange \(t,s\) if necessary.

\section{Prescribing a Frobenius line}

We will use the following observation twice. Throughout, an open set of lines is taken in the \(2\)-adic topology on rational points of a projective space.

\begin{stmt}{Lemma 5.1}
Let \(V\) be a lisse orthogonal \(\mathbb Q_2\)-sheaf on a smooth geometrically connected curve over a finite field of odd characteristic. Suppose its rank is odd and at least three, and the geometric algebraic monodromy contains \(\operatorname{SO}(V)\). Given a nonempty open set of nonisotropic lines at a geometric base point, one can find a closed point and an identification by a path such that the entire Tate subspace on its fibre is a line in this set.
\end{stmt}

\begin{proof}
The compact geometric image \(\Gamma\) stabilizes a \(\mathbb Z_2\)-lattice. Its intersection with a sufficiently deep principal congruence subgroup is infinite and admits convergent matrix logarithms. The \(\mathbb Q_2\)-span of those logarithms lies in \(\mathfrak{so}(V)\) and is nonzero and invariant under conjugation by \(\Gamma\), hence by its Zariski closure. It is an ideal and equals the whole Lie algebra. For instance after scalar extension and diagonalization the determinant-one sign changes separate the skew matrix units \(E_{ij}-E_{ji}\) by distinct characters indexed by unordered pairs in odd dimension. A nonzero invariant subspace therefore contains one such unit, and determinant-one signed permutations give all of them. Choose logarithms \(A_i\) forming a basis. The products \(\prod_i\exp(t_i A_i)\) for \(t_i\in\mathbb Z_2\) belong to \(\Gamma\) by approximation by integer powers. The inverse function theorem at zero shows that \(\Gamma\) contains a neighborhood of the identity in \(\operatorname{SO}(V)\).

For a line in our open set take a skew-adjoint endomorphism killing it and invertible on its perpendicular. Such an endomorphism exists by choosing a nondegenerate alternating form on that even-dimensional complement and using the symmetric form to identify it with its dual. Exponentiating a sufficiently small nonzero scalar multiple gives an element \(g\) of \(\Gamma\) with a simple eigenvalue one. All other eigenvalues avoid roots of unity. Indeed there are only finitely many roots of unity of degree at most the rank over \(\mathbb Q_2\) (bound the residue degree for the odd part and the ramification degree for the two-part). The exponential on a small enough ball is injective and has torsion-free image there.

This property persists on an open neighborhood in the arithmetic image. Restrict to determinant one, where odd rank forces an eigenvalue one. Its kernel line for \(g-1\) varies continuously on the simple locus. Avoiding all the other roots of unity is an open condition by finiteness. Choose a normal open subgroup \(N\) contained in the kernel of the determinant so that the coset \(gN\) lies in \(\operatorname{SO}(V)\) (hence every element of \(gN\) has determinant one) and remains in this neighborhood.

Pass to a finite constant extension on which the image in this finite quotient equals the geometric image (so \(\Gamma_{\mathrm{arith}}\cdot N=\Gamma_{\mathrm{geom}}\cdot N\)). The resulting connected Galois cover is geometrically connected. Chebotarev \cite[{Theorem 1.1}]{Me}, over sufficiently large finite extensions of those constants, gives a rational point with the required Frobenius conjugacy class in the quotient; because the arithmetic and geometric images agree modulo \(N\), the conjugating element may be chosen in \(\Gamma_{\mathrm{geom}}\) modulo \(N\). Here we use arithmetic Frobenius, or invert the target if using geometric Frobenius. A path absorbs the conjugation. Descending the point to its field of definition does not change the Tate subspace, since taking a positive power has no effect on the vectors fixed by some power. This proves the assertion.
\end{proof}

When the sheaf is part of a larger geometric construction we transport the entire construction along the chosen path. In particular congruences on the prescribed line can be expressed using auxiliary lattices at the base point, without requiring a global basis.

\section{The threefold over the algebraic closure of a finite field}

The primitive invariant part \(H^\perp\) in \(L_Y\otimes\mathbb Q_2\) has rank three. Katz \cite[{Corollary 8.7}]{K} gives geometric monodromy \(\mathrm O_3\) for this part of (12). In his notation the weights are \((1,1,1,1)\), degree four, and the character is trivial. His base \(R_0[1/2]=\mathbb Z[1/2,\zeta_4]\) in Theorem 5.3 inverts the degree times the least common multiple of the weights and the coefficient prime (so the family is defined over \(\mathbb F_p(\zeta_4)\) when \(p\equiv 3\pmod 4\)). Thus the result applies in every odd characteristic, including three. The twist does not affect geometric monodromy.

In the marking (13) prescribe a generator
\[
                w=(4a,b_0,c_0,d_0)\in H^\perp,\qquad
                a,b_0\ \text{odd},\quad c_0\ \text{even},\quad
                d_0\equiv2\pmod4.
 \tag{16}
\]
These conditions on a primitive generator define an open set of lines. To see nonemptiness, take \(a=b_0=1\) and put \(P=C+2k_0\), \(Q=D+2k_0\). The equation to solve is
\[
        16\beta k_0 a+4k_0 b_0+4aB+2a(C+D)+Pc_0+Qd_0=0.
 \tag{17}
\]
Here \(P\) is a unit and \(Q\) is even. The resulting \(c_0\) is even. The square \(w^2/4\) is \(16\beta a^2+8ab_0+4a(c_0+d_0)+c_0^2+d_0^2\). Its quadratic coefficient after substitution is \(1+(Q/P)^2\), a unit. We can therefore choose \(d_0\) in the prescribed class avoiding zero square.

Apply Lemma 5.1 to obtain \(Y\) over a finite extension with primitive invariant Tate line generated by a primitive vector (still denoted \(w\)) satisfying (16). The integral invariant Tate lattice equals \(\mathbb Z_2H+\mathbb Z_2w\). Indeed \(H,w\) are independent modulo two by the \(t,f\) coordinates. By (13) this entire lattice has zero transgression.

\textbf{Simultaneous perpendicular.} Set \(R=c_0+2a\) and \(T=d_0+2a\). Then \(R\) is even and \(4\mid T\). Define
\[
 r=-\frac{PT-QR}{4(aP-k_0R)},\qquad
 j=-\frac{Q+4k_0r}{P},\qquad u=rf+jt+s.
 \tag{18}
\]
The numerator of the first fraction is divisible by four, and \(aP-k_0R\) is a unit. Hence \(r\) is integral and \(j\) even. The two orthogonality equations now follow from (18).
\[
 \frac{H\cdot u}{4}=4k_0r+Pj+Q=0,\qquad
 \frac{w\cdot u}{4}=4ar+Rj+T=0.
 \tag{19}
\]
Solving them together is important since in general \(H\cdot f\) need not vanish. We have \(\chi_Y(u)=0\) and \(v\cdot u=4r+2j+2\equiv2\bmod4\). This proves (9).

Let \(X=D_Y\) and choose \(b\) as in Lemma 3.1. Then \(\alpha\) defined by \(b\) has index eight. The product of a nonzero regular two-form on \(Y\) and an invariant differential on \(E\) descends through the \'etale quotient and trivializes the canonical bundle of \(X\). It remains to find a quadratic extension preserving the index.

\section{The family of quadratic covers}

Fix \(Y\) from \S{}6 and put \(B_0=Y/G\). The points with nontrivial stabilizer on \(Y\) are exactly those with two zero coordinates. Indeed a diagonal element fixing three nonzero coordinates must have all its entries equal, and a single nonzero coordinate is impossible on \(Y\). For each of the six choices of the two zero coordinates there are four points in one orbit. Their stabilizer is cyclic of order four, with tangent weights \(1,-1\). The completed quotient is thus given by
\[
              UV=W^4,\qquad U=x^4,\quad V=y^4,\quad W=xy.
 \tag{20}
\]
Here \(x,y\) are parameters in the two missing coordinates. Write \(Z\to B_0\) for the minimal resolution. At each singularity there is a chain of three smooth rational curves of square \(-2\). This follows also by blowing up the origin in (20), giving two exceptional lines meeting at a remaining ordinary double point in the \(W\) chart, and resolving that point. Both blowups are crepant by adjunction for a hypersurface of multiplicity two in a smooth threefold, giving the squares by adjunction on the surface. This description works over the odd characteristics under consideration.

Choose \(N\) sufficiently large and divisible by four. The linearized \(\mathcal O_Y(N)\) descends to an ample \(M\) on \(B_0\). For example the fourth powers of the projective coordinates are invariant sections without common zero and give a finite map on the quotient, with \(\mathcal O_Y(4)\) pulled back from the target. Use the complete linear system of \(M\boxtimes\mathcal O(2)\) on \(B_0\times\mathbb P^1\) and pull it back to \(Y\times\mathbb P^1\). It is the system of invariant equations
\[
           A_0 T_0^2 + A_1 T_0T_1 + A_2 T_1^2=0,\qquad
           A_i\in H^0(B_0,M).
 \tag{21}
\]
We take \(M\) sufficiently positive for arbitrary jets of order at most two at any two distinct smooth points together with arbitrary values and first jets in the quotient local rings at all six special points. Such simultaneous separation follows from uniform Serre vanishing on the Hilbert schemes of bounded-length subschemes. Equivalently, after a fixed very ample embedding one can interpolate on any scheme of length at most \(r\) by forms of degree at most \(r-1\). In an affine chart containing its support the spaces of polynomials of successive degrees in the finite coordinate algebra strictly increase until they span.

A general triple has no common zero by a dimension count, and gives two distinct roots over each special point. On the free locus, value and first derivatives in the three directions are independent linear conditions for singularity. This proves smoothness of the general pullback \(S\) there, and a simple root gives smoothness at the remaining points. The projection \(q:S\to Y\) is finite flat of degree two, since the fibre length is two everywhere, also seen by making a coefficient a unit locally after a change of coordinates. The same equation on \(Z\times\mathbb P^1\) defines a smooth double cover \(\pi:Z'\to Z\). It resolves \(S/G\) by base change, with two disjoint copies of each exceptional chain, because (21) is \'etale over a neighborhood of the singular points downstairs. Write \(h\) for the point class from \(\mathbb P^1\) on either surface.

\subsection*{Weak Lefschetz with the exceptional curves}

The restriction maps
\[
 H^2(Y)\oplus\mathbb Z_2 h\longrightarrow H^2(S),\qquad
 H^2(Z)\oplus\mathbb Z_2 h\longrightarrow H^2(Z')
 \tag{22}
\]
are primitive injections. We justify the statement first with \(\mathbb F_2\) coefficients. For \(Y\times\mathbb P^1\) the complement of \(S\) is affine of dimension three. The complement of \(Z'\) in \(Z\times\mathbb P^1\) maps properly to the affine complement of (21) on \(B_0\times\mathbb P^1\). Its positive higher direct images are supported on the six closed curves over the singular points and vanish above degree two by proper base change. These curves are affine, each a projective line minus two points. Artin vanishing \cite[{Corollary 3.2}]{A} on them and on the affine threefold, followed by Leray, gives vanishing above degree three on this complement too. Both complements are smooth. By Poincar\'e duality their compactly supported cohomology vanishes below degree three. The restriction sequences yield isomorphisms in degrees zero and one and injections in degree two. In particular \(S\) and \(Z'\) are connected, and \(H^1(S,\mathbb F_2)=0\).

Also \(H^1(Z,\mathbb F_2)=0\). Here are details accounting for the even quotient degree. A double \'etale cover restricts on the regular open of \(B_0\) to a cover trivialized by the free locus of \(Y\), by purity for the punctured smooth surface and vanishing on the K3 surface. It therefore corresponds to a character \(G\to\mathbb Z/2\). In the strict local neighborhood of a singular point the resolution has zero first mod-two cohomology by proper base change, since the exceptional fibre is a tree. Thus this character vanishes on the local stabilizer. Indeed the punctured strict local quotient has the connected cover given by the punctured strict local surface upstairs with that stabilizer as deck group. The six stabilizers generate \(G\), since they contain the diagonal elements with opposite exponents in any chosen pair of positions. The character is trivial, and restriction on covers is faithful here by normality. In fact a splitting on the dense open extends by taking the closures of its two generic sections.

It follows that all four surfaces have vanishing mod-two first cohomology. Their integral second cohomology groups are free, reduce onto mod-two cohomology and have unimodular intersection pairings by duality and the coefficient sequence. This proves (22).

\section{Integral comparison with the quotient}

Use the maps
\[
      \rho:H^2(Z)\to L_Y,\qquad \rho':H^2(Z')\to L_S
 \tag{23}
\]
obtained by restricting off the exceptional curves, pulling back along the free quotient, and extending over the missing points. They also exist with finite coefficients. Purity \cite[{Theorem 2.3.1}]{CS} makes the last extension unique since the omitted points have codimension two.

\begin{stmt}{Lemma 8.1}
The images in (23) are exactly \(\ker\chi_Y,\ker\chi_S\). Their kernels are the saturations of the exceptional spans. The diagram commutes with pullback and trace, in particular
\[
                     q_*\rho'=\rho\,\pi_* .
 \tag{24}
\]
For \(\rho'\) the mod-two kernel has dimension at most \(36+3\). Rationally each map identifies the perpendicular to the exceptional curves with the corresponding invariant space, multiplying its pairing by \(16\).
\end{stmt}

\begin{proof}
On the resolution the restriction to the exceptional complement is surjective on degree two, with kernel generated by the exceptional classes. Indeed the support sequence and duality identify the obstruction with first homology of the exceptional forest, which is zero, and the support group in degree two with the span of the components. Equivalently, glue the components one leaf at a time using purity. At the new intersection point the degree-four support maps injectively to that of the new component, since the point has degree one. This proves the vanishing of degree-three supports also integrally.

The free locus upstairs still has zero first cohomology, and unchanged second cohomology. Its Cartan--Leray edge image is the kernel of (7) by naturality. This proves the image statement. Pullback on the free quotient has kernel in degree two coming from \(H^2(G,\mathbb Z_2)\), possibly nonzero. The integral kernel is the saturation of the exceptional span, since the target is free and rational pullback on the free quotient is injective. At finite level with \(\mathbb F_2\) coefficients the group \(H^2(G,\mathbb F_2)\) has dimension three by the cyclic calculation and K\"unneth, proving the bound.

Pullbacks and finite flat traces commute by the cartesian squares over the free loci. This gives (24) by uniqueness of extension. For the rational pairing one may resolve the graph of the quotient map to the resolution, or use the following direct calculation. An exceptional perpendicular class restricts to zero on the exceptional forest and hence lifts to compactly supported cohomology of its complement. Compute its pairing there with the restriction of any second class. The pullback on the finite \'etale locus scales the integral by the degree, and mapping the compactly supported class to ordinary cohomology upstairs gives precisely (23). The exceptional intersection matrices are nonsingular over \(\mathbb Q_2\), proving the claim.
\end{proof}

Let
\[
 V=\big(q^*L_Y+\mathbb Z_2 h\big)^\perp
                    \ \subset\ L_S\otimes\mathbb Q_2.
 \tag{25}
\]
The old invariant classes together with \(h\) span a nondegenerate subspace. Its form on the old lattice is twice the original, \(h^2=0\), and \(h\cdot q^*x=NH\cdot x\). The Schur complement is \(-N^2H^2/2\ne0\). By (23) and (24) the space \(V\) identifies with the perpendicular \(V'\) in \(H^2(Z')_{\mathbb Q_2}\) to the exceptional components, \(\pi^*H^2(Z)\) and \(h\). Indeed the old exceptional components pull back to sums of components, the pullback of their perpendicular is orthogonal to all the new components, and \(h\) restricts trivially on each exceptional component.

The rank of \(V\) is odd and grows without bound. To see this, \(b_2(Z)=4+18=22\) by (23), and \(b_2(Z')=36+5+\dim V\). The smooth branch curve on \(Z\) has class \(2M\) pulled back from \(B_0\), by the quadratic discriminant. It is smooth because it is the branch divisor of a smooth double cover in odd characteristic. Write \(D\) for this divisor. The Euler number of \(Z'\) is
\[
                  2e(Z)-e(D)=2e(Z)+D\cdot(D+K_Z).
 \tag{26}
\]
For example, this follows by viewing the double cover as a hypersurface in the total space of the pulled-back line bundle \(M\) on \(Z\), with normal bundle pulled back from \(M^2\). The Euler number equals the degree of the top Chern class by self-intersection of the diagonal and K\"unneth. The second Chern number here is twice the degree of \(c_2(Z)+K_Z M+2M^2\) by adjunction. The invariant two-form descends on the free quotient and extends without zeros by crepancy, so \(K_Z=0\). By \S{}7 and duality \(b_1(Z)=b_3(Z)=0\), hence \(e(Z)=24\). Noether's formula gives \(\chi(\mathcal O_Z)=2\) and thus \(H^1(Z,\mathcal O_Z)=0\), so \(Z\) is a K3 surface. Since \(16M^2=(NH)^2=4N^2\), (26) gives \(e(Z')=48+N^2\). As \(b_1(Z')=b_3(Z')=0\), we obtain \(\dim V=N^2+5\), odd and unbounded.

\section{Monodromy with fixed values in characteristic zero}

We prove the monodromy assertion needed for (25), starting over \(\mathbb C\) with any smooth Dwork member. Here cohomology has rational coefficients. We take \(N\) sufficiently large throughout.

\begin{stmt}{Proposition 9.1}
The geometric algebraic monodromy on \(V\) over the smooth locus of the full linear system (21) is the full orthogonal group.
\end{stmt}

\begin{proof}
Consider first an affine space \(\mathcal A\) of triples with the three values fixed in chosen trivializations at each of the six singular points of \(B_0\), specifying a quadratic with two distinct roots at each. Over every point of \(Y\times\mathbb P^1\) off the six special orbits times \(\mathbb P^1\), membership in the universal surface is one independent affine equation on \(\mathcal A\). Hence that open of the total incidence \(\mathcal I\) is an affine bundle. Over the omitted locus the incidence consists of copies of \(\mathcal A\) above the prescribed roots. There \(\mathcal I\) is smooth by the simple-root condition, and the omitted subsets have codimension two. Consequently
\[
 H^2(Y\times\mathbb P^1,\mathbb Q)\xrightarrow{\ \sim\ } H^2(\mathcal I,\mathbb Q).
 \tag{27}
\]
Indeed removing the finitely many vertical lines downstairs in \(Y\times\mathbb P^1\) and removing the copies of \(\mathcal A\) in \(\mathcal I\) both preserve second cohomology by purity. The two open cohomology groups identify by the affine bundle.

Over the smooth parameter open the invariant cycle theorem \cite[{Corollary 4.1.2 and its proof}]{DH} gives that every monodromy-fixed class is the restriction of a class on a smooth projective compactification of the smooth family. To be precise, take a smooth projective compactification of the \textbf{whole} smooth variety \(\mathcal I\), retaining \(\mathcal I\) as an open, by resolving a projective closure \cite[{pp. 1, 18--19 of the author version}]{EH}. Strong resolution is an isomorphism over the smooth locus. It also compactifies the smooth family. Restriction therefore factors through (27). Conversely all ambient classes are invariant. Taking \(G\)-invariants is exact rationally and the fixed ambient subspace is nondegenerate as in \S{}8. Thus \(V\) has no monodromy-fixed vector.

We describe the discriminant in \(\mathcal A\) in detail. The incidence of a singular point on the free quotient times \(\mathbb P^1\) imposes four independent linear conditions at each point, namely the value, two base derivatives and one fibre derivative. It is irreducible of dimension \(\dim\mathcal A-1\). The Hessian can be an arbitrary nondegenerate symmetric matrix there, by the jet separation of \S{}7 and the full quadratic in the last coordinate. Two singular points over distinct free base points impose eight independent conditions with six parameters. Two singular directions over one free base point force the quadratic itself to vanish identically there and both base derivative quadratics to vanish at the two specified directions. These are seven conditions with four parameters. Finally there is no singularity over a special orbit. It follows that the discriminant is a single irreducible hypersurface and its general member has exactly one free orbit of ordinary double points. The discriminant is smooth there since the critical point moves uniquely by the Hessian criterion and the critical value has nonzero differential in the parameter direction. These arguments also hold in odd characteristic.

A meridian acts on the full middle cohomology by the product of the Picard--Lefschetz reflections at the disjoint nodes \cite[{\S{}4.2}]{DW}. More explicitly, choose a vanishing sphere \(\delta\) at one node and translate its orientation to all other nodes of its free orbit. Apply the single-node formula \cite[{\S{}4.2.1}]{DW} in each of the disjoint local balls. The complement contributes trivial local monodromy and the distinct vanishing spheres are mutually orthogonal, so their contributions add independently. With \(\Delta=\sum_{g\in G}g\delta\) the action on the invariant space is
\[
             x\longmapsto x+\frac{x\cdot\Delta}{16}\Delta,\qquad
             \Delta^2=-32.
 \tag{28}
\]
This follows from the individual squares \(-2\), mutual orthogonality and equality of all the pairings with invariant \(x\). The sum lies in \(V\) since all the ambient classes are fixed. In particular this is a genuine reflection.

The fundamental group of the discriminant complement in the affine space is generated by conjugate meridians. Indeed fill any loop in the affine space by a disk and put it in general position away from the singular locus and transverse to the smooth part of the discriminant. The smooth part is connected by irreducibility. Thus the normals in (28) form one orbit up to sign. They span \(V\) since their common perpendicular is fixed. The representation is absolutely irreducible. A stable subspace pairing nontrivially with one normal contains it by the reflection formula, hence contains every normal, and a subspace pairing trivially with them all is zero.

The real form is indefinite. The negative vectors have just been exhibited. For positive directions use adjunction. Sections of \(\mathcal O_Y(N)\) invariant under \(G\) give invariant two-forms on \(S\), since
\[
      K_{Y\times\mathbb P^1}(S)\simeq\mathcal O_Y(N)\boxtimes\mathcal O
 \tag{29}
\]
equivariantly, and \(H^0(K_{Y\times\mathbb P^1})=0\). Their number grows with \(N\), while the ambient holomorphic two-forms span one line. The real and imaginary parts of a nonzero new holomorphic two-form give positive directions in \(V\) by the surface intersection form. Here projection to the ambient perpendicular respects Hodge type.

A finite group would preserve a positive definite real form by averaging, impossible by absolute irreducibility and indefiniteness. Apply the symmetric reflection lemma \cite[{Lemma $4.4.2^{\mathrm{s}}$}]{DW} to the Zariski closure over \(\mathbb C\). After scaling a normal to square two, its orbit under the closure spans, and the reflections in that orbit generate the closure algebraically by conjugation and (28). Thus the closure is the full orthogonal group. The fixed-value affine family maps to the full linear system, so the same holds there.
\end{proof}

\section{A pencil in mixed characteristic}

\begin{stmt}{Proposition 10.1}
Over \(k=\overline{\mathbb F}_p\) for each odd \(p\), there is a pencil in (21) on whose smooth finite-cover open the geometric algebraic monodromy on \(V\) contains \(\mathrm{SO}(V)\).
\end{stmt}

\begin{proof}
We take a pencil in the full projective system. Fixing the six quadratics before taking a pencil could introduce a bad fibre at infinity. We may make a preliminary choice of a characteristic-zero lift of \(Y\) and then take \(N\) large enough for the jet conditions and \S{}9 on that lift as well as for \S{}7 on the special fibre. We describe all divisorial degenerations of the full system, including those at the special points.

Off the special points the incidence argument of \S{}9 applies without imposing any prescribed values. The divisor of free singularities has general member with a single free orbit of nondegenerate nodes, and is generically transverse to a parameter direction. Over each of the six special points a second kind of divisor occurs, the vanishing of the discriminant of the corresponding binary quadratic. Evaluation is onto, these six divisors are irreducible and distinct, and the locus of a zero quadratic at a specified special point has codimension three. For a nonzero quadratic with a double root the first derivatives in both surface directions vanish by invariance. In local parameters of weights \(1,-1\) and a parameter \(z\) at the root, the quadratic part is
\[
                          \lambda xy+\mu z^2,\qquad \mu\ne0.
 \tag{30}
\]
The coefficient \(\lambda\) can be varied using the jet of \(W\) from (20) independently of the value. It is nonzero at a general such member. The Hessian determinant of (30) is \(-2\lambda^2\mu\ne0\) in odd characteristic. The root collision is smoothed transversely by varying the value at the root. A further collision or a free singularity is avoided by the independent jet conditions. Thus a general point of this divisor gives one orbit of four ordinary nodes. This exhausts the possibilities, including the closures of the free incidence, by properness of the singular incidence on \(Y\times\mathbb P^1\).

Choose a line \(\bar\ell\) in the full projective linear system \(\mathbb P^M_k\) (\(M\ge 2\)) meeting all these divisors transversely in their good loci and avoiding the subsets of codimension at least two above. This is possible by the dimension counts: in the Grassmannian of lines in \(\mathbb P^M_k\) (of dimension \(2M-2\)), lines meeting a codimension-two subset have dimension at most \((M-2)+(M-1)=2M-3\), and lines tangent to the smooth locus of a hypersurface lie in a proper closed subset of dimension at most \((M-1)+(M-2)=2M-3<2M-2\). Require also a nonempty open with finite projection, removing any further parameters with nonfinite projection at the end. Everything is defined over some finite field extension. Lift \(Y\) and \(\bar\ell\) over an excellent strictly henselian discrete valuation ring \(R\) of mixed characteristic with residue field \(k\), using the strict henselization of a number ring at a place above \(p\). The spaces of invariant sections lift freely. Indeed degree-\(N\) sections are given by homogeneous polynomials modulo the equation times polynomials of degree \(N-4\), the corresponding modules commute with base change, and taking invariants is split by averaging.

We now choose an \(R\)-line \(\ell\subset\mathbb P^M_R\) lifting \(\bar\ell\), holding the lift of \(Y\) fixed, so that its complex fibre satisfies the Hamm--L\^e Lefschetz theorem verbatim. Write \(\bar\ell=\bar H_1\cap\cdots\cap\bar H_{M-1}\) as the intersection of \(M-1\) linearly independent hyperplanes over \(k\). Because \(R\) is strictly henselian of residue characteristic \(p\ne2\), we have \(1/2\in R\) and \(X^2+1\) splits in \(R\) by Hensel's lemma, so \(\mathbb Z[\zeta_4,1/2]\subset R\) and \(p\mathbb Z[\zeta_4,1/2]\subset\mathfrak m_R\). Fixing an embedding \(K_0=\operatorname{Frac}(R)\hookrightarrow\mathbb C\), the coset \(a+\mathfrak m_R\) of any \(a\in R\) contains \(a+p\mathbb Z[\zeta_4,1/2]\) and is therefore Euclidean dense in \(\mathbb C\). Hence for each \(j=1,\ldots,M-1\), the set of \(R\)-hyperplanes lifting \(\bar H_j\) is Euclidean dense in the dual projective space \((\mathbb P^M_{\mathbb C})^\vee\). Put \(X_0=\mathbb P^M_{\mathbb C}\) and let \(Z_0\subset X_0\) be the discriminant hypersurface (so \(X_0\setminus Z_0\) is smooth of complex dimension \(M\)). Inductively for \(j=1,\ldots,M-1\), given \(R\)-hyperplanes \(H_1,\ldots,H_{j-1}\) lifting \(\bar H_1,\ldots,\bar H_{j-1}\) such that \(X_{j-1}=H_1\cap\cdots\cap H_{j-1}\subset\mathbb P^M_{\mathbb C}\) has dimension \(M-j+1\ge2\) and \(X_{j-1}\setminus Z_{j-1}\) is smooth (where \(Z_{j-1}=X_{j-1}\cap Z_0\)), apply \cite[{Theorem 1.1.3}]{HL} (see also \cite[{\S{}\S{}1.3.2--1.3.3, 1.4.1--1.4.2}]{HL}) to \((X_{j-1},Z_{j-1})\subset\mathbb P^M_{\mathbb C}\). This yields a Euclidean open dense subset \(\Omega_j\subset(\mathbb P^M_{\mathbb C})^\vee\) such that for every \(H\in\Omega_j\) (intersected with the nonempty Zariski-open locus of hyperplanes not containing \(X_{j-1}\) and cutting \(X_{j-1}\setminus Z_{j-1}\) smoothly), the space \(X_{j-1}\setminus Z_{j-1}\) has the homotopy type of \(H\cap(X_{j-1}\setminus Z_{j-1})\) with cells of real index at least \(\dim_{\mathbb C} X_{j-1}=M-j+1\ge2\) attached. By Euclidean density of \(R\)-lifts of \(\bar H_j\), pick an \(R\)-hyperplane \(H_j\in\Omega_j\) lifting \(\bar H_j\), and set \(X_j=H_j\cap X_{j-1}\). Since \(\bar H_1,\ldots,\bar H_{M-1}\) are linearly independent over \(k\), their lifts \(H_1,\ldots,H_{M-1}\) are linearly independent over the local ring \(R\), so \(\ell=H_1\cap\cdots\cap H_{M-1}\subset\mathbb P^M_R\) is an \(R\)-line lifting \(\bar\ell\). At each step \(j=1,\ldots,M-1\), attaching cells of real index at least two induces a surjection on topological fundamental groups, so composing them gives a surjection from the punctured complex line \(\ell_{\mathbb C}\setminus Z_0\) onto \(\mathbb P^M_{\mathbb C}\setminus Z_0\). By comparison, the geometric \(2\)-adic monodromy therefore has Zariski closure containing the special orthogonal group by Proposition 9.1. The comparison applies to the whole middle cohomology and its invariant ambient perpendicular, which is defined by algebraic action, restriction and pairing. Zariski density transfers because the complex monodromy matrices in a rational basis are rational and the \(2\)-adic image contains their image under comparison.

We verify that passing to the special fibre retains this connected monodromy. In the relative singular incidence of the pencil the defining equations are the surface equation and its three spatial derivatives. At each of the nodes their Jacobian in the line parameter and spatial variables is invertible by transversality and the Hessian calculation. The incidence is proper, and hence finite \'etale over the trait. Indeed the bad locus of the \'etale criterion is closed and has empty special fibre, so is empty by properness. The nodes lift uniquely to disjoint sections. All nodes in an orbit give the same parameter section by equivariance and uniqueness. Distinct such parameter sections have distinct reductions. These are all the punctures needed for the smooth proper family.

Take the double cover of the parameter line branched at the puncture sections, adding one disjoint section if needed to make their number even. It exists by the even degree on the projective line over a local ring and is smooth proper with geometrically connected fibres since two is invertible and the branch is nonempty and disjoint. On its open above the smooth pencil, pull back the locally constant sheaves \(H^2\) with coefficients \(\mathbb Z/2^m\). At every horizontal branch divisor the generic inertia becomes trivial. Indeed the local characteristic-zero monodromy is a product of commuting reflections in disjoint nodes, hence has order dividing two. The extra branch section, if used, already has trivial inertia. At the vertical generic point the system is already lisse. Normalize the covering surface of the trait in the finite frame covers. These finite normalizations are \'etale at all codimension-one points and hence everywhere by purity \cite[{X, Theorem 3.1}]{SG}. This extends the system compatibly at all levels.

For the resulting smooth proper parameter curve over the locally Noetherian trait \(\operatorname{Spec} R\), specialization on geometric fundamental groups is surjective by \cite[{X, Corollary 2.4}]{SG} (which reduces to \cite[{X, Corollary 2.3}]{SG} via completion). The systems on the two fibres come from the same extended systems, so their geometric images agree after identification of stalks. The ambient perpendicular transports under this identification on the open, using the fixed surface and the two projections. Removing finitely many points of a smooth curve surjects on fundamental groups of the complete curve. Also, passage to a double cover changes the image by at most finite index, so preserves the connected algebraic monodromy. Thus the special pencil has the required group. Finally remove any additional parameters with nonfinite projection, which again cannot reduce the image.
\end{proof}

\section{Prescribing the new Tate class}

Return to the chosen \(Y\) in \S{}6 and work over the parameter open of Proposition 10.1. We can and do take \(N\) so large that
\[
                        \dim V>36+3+23.
 \tag{31}
\]
The spaces \(V,V'\) and the comparison of \S{}8 vary as local systems. In detail, \(Z\) is fixed and \(Z'\) is the pullback of the quotient equation along the resolution. The exceptional curves above each chain vary in two copies indexed by the two roots, possibly permuted over the base. Restriction to the exceptional complement and the free quotient pullback give morphisms of cohomology sheaves. Extension across the omitted points is inverse to the restriction isomorphism by purity, also in families since the missing points form finite \'etale families. Thus the comparison maps and the mod-two conditions below are transported by paths. All choices of static data can be defined over a common finite field.

Inside \(H^2(Z')\) take the integral perpendicular \(J\) to the exceptional curves, \(\pi^*H^2(Z)\) and \(h\). This is saturated as the kernel of a map to a free module. Its rank equals \(\dim V\) by \S{}8. Hence \(J/2J\) embeds in mod-two cohomology. By Lemma 8.1 and (31) there exists \(z'\in J\) such that
\[
     (\rho'z')\bmod 2 \quad\text{lies outside the reduction of }
                      q^*H^2(Y)+\mathbb Z_2 h.
 \tag{32}
\]
Put \(z=\rho'z'\) integrally. The kernel modulo two has dimension at most \(39\) and even the full ambient space has rank only \(22+1=23\). One may perturb \(z'\) inside \(z'+2J\) to ensure nonzero square, since the rational pairing on \(J\) is nondegenerate and a nonzero polynomial cannot vanish on a ball. Its image is also nonisotropic.

Elements in a neighborhood of \(z'\) still satisfy (32). Via the rational isomorphism to \(V\) this specifies a nonempty open set of lines, by openness of the map from nonzero vectors to projective space. Apply Lemma 5.1 using Proposition 10.1. Thus we can choose a member \(S\) for which a representative \(z'\) as above maps to a generator of the unique rational Tate line in \(V\). Transport of the integral data permits the indicated choice in the lattice on this member.

It follows that
\[
       (L_S)_{\mathrm{Tate}}=
       \mathbb Z_2q^*H+\mathbb Z_2q^*w+\mathbb Z_2h+\mathbb Z_2z .
 \tag{33}
\]
Rationally the assertion follows from (25), nondegeneracy of the ambient space and the result of \S{}6. Integrally the first two vectors are independent modulo two in the old cohomology since the invariant submodule is saturated. By (22) the first three are independent modulo two on \(S\), and (32) adds the fourth. This proves saturation. All four have zero transgression. For the first two use naturality for \(q\) and \S{}6, for \(h\) use its linearization, and for \(z\) use Lemma 8.1.

\section{Preserving the test by trace}

The next step is integral. The trace of \(q^*u\) is \(2u\), which would lose the odd value in (11).

By Lemma 8.1 lift \(u\) to \(u_0\in H^2(Z)\). There is a primitive inclusion
\[
         \pi^*H^2(Z)\oplus\mathbb Z_2h\oplus\mathbb Z_2 z'
                    \ \subset\ H^2(Z').
 \tag{34}
\]
Indeed the first two summands are primitive together by (22). A dependence modulo two involving \(z'\) would map under \(\rho'\) to a violation of (32), by compatibility with pullback.

On the left side of (34) prescribe the functional
\[
           \pi^*x+mh+n z'\longmapsto u_0\cdot x .
 \tag{35}
\]
It extends integrally since (34) is primitive over the discrete valuation ring \(\mathbb Z_2\). By unimodularity it is represented by \(u'_0\in H^2(Z')\). Then \(\pi_*u'_0=u_0\) and \(u'_0\) annihilates \(h,z'\). In particular no condition on the individual pairings of \(u_0\) with exceptional curves has been imposed.

Put \(u'=\rho'u'_0\) and \(v'=q^*v\). Equations (24) and (35) give
\[
     q_*u'=u,\qquad v'\cdot u'=v\cdot q_*u'=v\cdot u\equiv2\pmod4.
 \tag{36}
\]
The same projection formula gives
\[
 u'\cdot q^*H=q_*u'\cdot H=u\cdot H=0,\qquad
 u'\cdot q^*w=q_*u'\cdot w=u\cdot w=0.
\]
Since \(h,z'\) on \(Z'\) are perpendicular to all exceptional components, the pairing formula of Lemma 8.1 applies even though \(u'_0\) need not be. Thus \(u'\cdot h=16(u'_0\cdot h)=0\) and \(u'\cdot z=16(u'_0\cdot z')=0\). These are exactly the remaining generators in (33). Finally \(\chi_S(u')=0\) by Lemma 8.1 and \(\chi_S(v')=1\) by naturality.

Let \(X'=D_S\) and \(F:X'\to X\) be induced by \(q\times1_E\). It is finite flat of degree two, as is seen after the \'etale base change \(Y\times E\to X\). Its source is smooth projective and connected. The class \(F^*b\) pulls back to \(v'-4\eta\) on \(S\times E\). Applying Lemma 3.1 with this very lift proves
\[
                 \operatorname{ind}(F^*\alpha)=8.
 \tag{37}
\]
This proves Theorem A over the algebraic closure of every finite field of odd characteristic.

\section{Lifting and extending the constants}

We give a specialization argument that uses the obstruction itself on the special fibre. Fix one of the examples over \(\overline{\mathbb F}_p\). As in \S{}10 use the strict henselization \(R\) of a number ring at a place above \(p\), with fraction field \(K_0\) algebraic over \(\mathbb Q\) and residue field \(\overline{\mathbb F}_p\). Lift the Dwork parameter and the invariant quadratic coefficients to \(R\). Lift a Weierstrass equation for \(E\) with unit discriminant and lift its marking, possible since four is invertible and the torsion is finite \'etale. The smoothness and finite-cover conditions persist by properness and the fibrewise equations. Thus we have smooth projective lifts \(\mathcal X,\mathcal X'\) of both quotient threefolds and a double cover between them. For the quotients one may use the relatively ample bundle obtained by tensoring translates of a relatively ample bundle and descending the resulting linearization.

Proper base change over the strictly henselian base gives an isomorphism
\[
 H^2_{\mathrm{et}}(\mathcal X,\mu_2)\longrightarrow H^2_{\mathrm{et}}(X,\mu_2).
 \tag{38}
\]
Lift \(b\bmod2\) by this map, take its Brauer image, and pull back to \(\mathcal X'\) as well. On either total space choose an Azumaya representative enlarged as in \S{}2, with Severi--Brauer scheme \(\mathcal P\). This is smooth proper over \(R\).

Suppose the index on the geometric generic threefold divides four. Over the geometric generic fibre of \(\mathcal P\) the construction in \S{}2 gives a codimension-four cycle whose class restricts to the fourth hyperplane power on the projective fibres. This cycle is defined over a finite extension of \(K_0\). Replace the trait by the corresponding normalized trait. Its residue field stays the same. Take the closure and specialize its cycle by intersection with the special fibre. The resulting class belongs to integral degree-eight cohomology with twist four, is Tate by algebraicity over \(\overline{\mathbb F}_p\), and still restricts to the fourth power. Indeed the cycle class of the closure on the smooth total scheme restricts by compatibility with the Cartier fibre Gysin map to the two cycle classes. This is the usual specialization of cycles, obtained by taking the divisor of a uniformizer on the horizontal closure with its multiplicities. Smooth proper base change identifies their cohomology classes. Restriction to projective fibres commutes with this identification, for instance along a section of the smooth threefold over the trait lifting a special point. The generator on projective space specializes to the generator, since the Azumaya algebra on the strictly henselian section splits.

Consequently (3)--(5) on the special fibre imply (2), contrary to (11) for \(X\) or to the identical pairing of \S{}12 for \(X'\). No irreducibility or linearity of the specialized cycle is required. The upper bound in Lemma 3.1 remains valid. Since an algebraic closure of \(K_0\) is \(\overline{\mathbb Q}\), this gives (1) over \(\overline{\mathbb Q}\). The canonical bundle of the lifted \(X\) is trivial by the same product form argument.

Finally extension of algebraically closed constants preserves the two indices. Here is a direct argument for the needed direction. If the index dropped, it would divide four, since scalar extension cannot increase the index and the original index is a power of two. The enlarged generic algebra would acquire a right ideal of reduced dimension four \cite[{\S{}2}]{CT}. Such an ideal is a point of the corresponding generalized Severi--Brauer variety over the enlarged function field. Its finitely many rational coordinates, equations and nonvanishing conditions spread over a finitely generated algebra of constants. Localize so that the denominators and required minors remain nonzero as rational functions. This is possible by expressing their numerators in finite linearly independent sets of functions over the original constants and keeping one coefficient nonzero for each. Specialize at a closed point of that algebra. Its residue field is the original algebraically closed field, giving the forbidden ideal there. This proves Theorem A in full.

\section{Raising the dimension with no new constants}

For clarity recall the valuation index formula of Tignol \cite[{Proposition 2.7}]{CT}. If \(a\in K^\times\) is a nonsquare, \(2\ne0\) in \(K\), and \(\theta\in\operatorname{Br}(K)\), then
\[
 \operatorname{ind}\big(\theta_{K((t))}+(a,t)\big)
              =2\operatorname{ind}\big(\theta_{K(\sqrt a)}\big).
 \tag{39}
\]
Here \((a,t)\) denotes the quaternion class. In our application the division algebra \(D\) representing \(\theta\) remains division over \(L=K(\sqrt a)\). One can see the formula directly in this case. Write \(\sigma\) for the nontrivial automorphism of \(L/K\), extended by the identity on \(D\). The tensor product of \(D\) with the indicated Laurent quaternion algebra is the skew Laurent series ring over \(D_L\) with variable \(j\) satisfying
\[
                        j^2=t,\qquad jx=\sigma(x)j\quad(x\in D_L).
 \tag{40}
\]
Separating even and odd powers identifies the two algebras. The lowest term of a product of nonzero series is nonzero, so the finite-dimensional central simple algebra is division and has twice the original degree.

Start with \(K=k(X)\) and write the extension in Theorem A as \(K(\sqrt a)\). Inductively assume a period-two class \(\theta\) of index \(2^m\) on \(K\) is given with a quadratic extension retaining that index. On \(K(t)\) set \(\theta_+=\theta+(a,t)\), with scalar extension understood. The tensor product bounds the index by \(2^{m+1}\), and (39) gives equality already after completion. Its period divides two and it is nonzero.

The element \(1+t\) is a nonsquare in \(K(t)\) by its simple zero at \(-1\). It has a square root in \(K((t))\) by Hensel's lemma at \(t=0\), since the derivative at the root one of the reduction is two. Thus
\[
                 K(t)\subset K(t)(\sqrt{1+t})\subset K((t)).
 \tag{41}
\]
The indices at the two ends are the same, so the middle extension preserves the index. This supplies the quadratic extension for the next step. Starting at \(m=3\) and using a fresh variable at each step proves Theorem B.\hfill$\square$

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\end{document}